\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.12in,top=1in,bottom=1.06in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem,fancyhdr,tikz}
\definecolor{ink}{HTML}{005B68}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={Feasible block lengths in three-pair undirected networks},
 pdfauthor={Joshua Nunley},pdfkeywords={network coding, multiple unicast, integer tables, pathwidth}]{hyperref}
\newcommand{\N}{\mathbb N_0}
\newcommand{\PP}{\Pi_2^{\mathrm P}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\Spec}{\mathcal S}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries Feasible block lengths in three-pair\\undirected networks}
\author{Joshua Nunley}
\date{\small 21 December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
At the maximum common rate of an undirected network, which integer block lengths permit zero-error communication? We construct simple unit-capacity networks with three disjoint pairs in which the answer on an entire interval encodes an arbitrary projected Boolean formula. A formula with $c$ clauses and $r$ input bits takes $O(c+r+1)$ vertices. For $0\le i<2^r$, length $2^r+i$ works exactly when input $i$ has a satisfying extension. Every length from $2^{r+1}$ on works.

The networks have three saturated cuts. Even with nonlinear interaction on any fixed schedule, feasibility is equivalent to an integer table with three prescribed margins. In this class membership is NP-complete even at a fixed positive length. Tail inclusion, containment and equality of length sets are $\PP$-complete. Binary-length hardness persists at bounded pathwidth.

Every additive submonoid of the nonnegative integers occurs at a specified demand. Among those generated by integers at most $M$, the worst minimum number of vertices is of order $M/\log(2+\min\{w,M\})$ at pathwidth at most $w$, uniformly above a constant width, with nonterminal degrees at most six. The counting lower bound allows arbitrary simple unit networks with this degree bound.
\end{abstract}
\noindent\small OpenAI Codex developed the results and proofs and drafted this manuscript under the author's direction. Section~\ref{sec:scope} describes the verification.\normalsize
\section{The finite question}

Suppose three source--sink pairs can each send $d$ bits per use of a network. A fractional routing can certify this rate without saying whether one use suffices. Even the least number of uses misses part of the question. If five and six uses work, eleven must work by concatenation. What about seven? We will see a network where every length from eight on works, yet seven fails for every code.

\lab{Model.}
The pairs $(S_i,T_i)$, $i=0,1,2$, have six distinct terminals. Edges are undirected. At length $m\in\N$, source $S_i$ alone holds a message with $2^{m d_i}$ possibilities. The $d_i$ are specified nonnegative integers. Every message tuple is possible, and each $T_i$ must recover its own message exactly. There is no side information. A protocol chooses in advance a finite schedule of directed edge uses with a fixed finite alphabet for each use. The product of the alphabet sizes on an edge of capacity $c_e$, counting both directions, is at most $2^{m c_e}$. The sender can apply any function of its initial information and earlier received symbols. Simultaneous transmissions can be serialized. The protocol may depend on $m$. The schedule, alphabet sizes and directions cannot signal the data.

Write $\Spec(G)$ for all feasible lengths, including zero, with demands understood. A common demand has $d_i=d$ for every $i$. At a feasible positive length it gives common rate $d$. We count vertices including terminals. Intervals of lengths denote integers and logarithms are to base two.

\lab{The class for the decision problems.}
Take disjoint layers $S,V,W,T$ in that order, with edges only between successive layers. Write $R_{vi},M_{vw},C_{wi}$ for the respective capacities on $S_iv,vw,wT_i$, omitting zero edges. Call the data \emph{balanced} if
\begin{equation}\label{eq:balance}
 \sum_v R_{vi}=\sum_w C_{wi}=d_i,\qquad
 \sum_i R_{vi}=\sum_w M_{vw},\qquad
 \sum_v M_{vw}=\sum_i C_{wi}.
\end{equation}
The \emph{unit class} has these balances and all three arrays binary. Each of its three layer cuts has capacity $L=\sum_i d_i$. A common demand feasible at any positive length maximizes the common rate by the cut bound. The same bound holds on closing the zero-error rate region.

\begin{theorem}[Boolean windows]\label{th:window}
Let $f$ be a three-CNF with $c$ clauses and $r$ distinct designated variables. The rest are existential. Put $N=2^r$. One can construct a network in the unit class with at most
\[
                  66(28c+14r+25)+6
\]
vertices and spectrum
\begin{equation}\label{eq:window}
 \{0\}\ \cup\ \{N+i:0\le i<N,\ \exists y\ f(i,y)\}\ \cup\ [2N,\infty).
\end{equation}
Input $i$ uses $r$ bits, least significant first. The demand is common, positive and maximum. The graph is simple and bipartite, with diameter at most six and nonterminal degree at most six. Construction takes linear word operations given indexed occurrences and dense variable names.
\end{theorem}

\begin{theorem}[Complexity]\label{th:complexity}
For explicitly given networks in the unit class, the following statements hold.
\begin{enumerate}[label=(\roman*)]
\item Membership is $\NP$-complete. For each fixed $B\ge1$, hardness at length $B$ holds even when the only possible spectra are $\{0\}\cup[B,\infty)$ and $\{0\}\cup[B+1,\infty)$.
\item Testing $[B,\infty)\subseteq\Spec(G)$ for binary $B>0$, containment of one spectrum in another and equality of spectra are $\PP$-complete.
\item On $[2^r,2^{r+1})$, families of polynomial order in $r$ recognize exactly $\NP/\mathrm{poly}$ on $r$ input bits. Polynomial-time constructible families recognize exactly $\NP$.
\item Counting distinct feasible lengths in a binary interval is complete for $\#\!\cdot\NP$ under parsimonious reductions. Counting missing lengths is complete for $\#\!\cdot\mathrm{coNP}$ in the same sense.
\end{enumerate}
The hardness constructions have the graph and rate restrictions of Theorem~\ref{th:window} and cofinite spectra. For binary query length, membership hardness and the hardness in (ii) and (iv) persist at bounded pathwidth.
\end{theorem}

A cofinite spectrum misses only finitely many lengths. Section~\ref{sec:complexity} specifies the quantifiers and encodings. A single graph has eventually periodic membership. In part (iii) the graph may vary with the input size.

\begin{theorem}[Representation size]\label{th:size}
Every additive submonoid of $\N$ is a spectrum in the unit class. Positive generators $g_j$ suffice with $O(1+\sum_j\log(1+g_j))$ vertices and bounded pathwidth. For multiples of $q\ge1$, at most $264\lfloor\log q\rfloor+600$ vertices suffice.

Let $F(M,w)$ be the worst minimum order to represent a monoid generated by a subset of $[1,M]$. Minimize over simple undirected unit graphs on three disjoint pairs with a specified positive common integer demand, nonterminal degrees at most six and pathwidth at most $w$. For an absolute $w_0$, uniformly in $w\ge w_0$ as $M$ grows,
\[
              F(M,w)=\Theta\!\left(\frac{M}{\log(2+\min\{w,M\})}\right).
\]
The result holds also for cofinite members alone, or if $M$ instead bounds the conductor of a cofinite monoid. Without the width restriction the order is $\Theta(M/\log(2+M))$. All upper bounds use the unit class and diameter at most six. For nonzero monoids the constructed demand is maximum.
\end{theorem}

The conductor is the least $a\ge0$ with $[a,\infty)$ in the monoid. The monoid $\{0\}$ is specified at an infeasible positive demand. The size measure charges vertices, leaving protocols unrestricted.

\subsection{Relation to prior work}

\lab{Exact attainment.}
Ganz~\cite[Theorem 16.1 and Corollary 16.3]{ganz} already realizes every additive submonoid as the attaining widths at a prescribed base in directed single-unicast index coding. His unrestricted construction at broadcast rate four even allows different monoids at finitely many primes with a default elsewhere. His Theorem 17.1 realizes multiples of $2^a$ over the binary alphabet with $O(a+1)$ vertices. His Proposition 18.1 transfers these widths to directed networks with a central bundle and one pair per message. Das and Rai~\cite{das} obtained prescribed divisibility of vector linear message dimensions. Our question fixes three undirected pairs with shared edge capacities and arbitrary functions. We control the cost of describing a whole interval and of prescribing an entire spectrum under degree and pathwidth restrictions.

\lab{Routing and coding.}
Unbounded routing denominators for three commodities go back to Lomonosov, as discussed by Hirai~\cite[Section 1]{hirai}. Liu, Li and Li~\cite{liu} study coding advantage for closures of rate regions in the fixed-schedule model. Nunley~\cite{two} proves a fractional routing result for two stages. Here a protocol can interact across the three cuts in any order. At saturation the exact alphabet cardinalities yield a routing at the \emph{same} binary length. This finite step excludes even nonlinear solutions at missing lengths. We make no claim about coding advantage away from saturation.

\lab{Tables.}
De Loera and Onn~\cite{tables,slim} established complexity and universality results for three-way tables, including integer-preserving representations with one dimension three. Yu~\cite[Sections 3--4]{yu} uses literal equations and occurrence cycles in a slim construction allowing line sums of two. Yu's prescribed vertex denominators in assignment polytopes concern individual vertices. Here the question is whether \emph{any} point exists on a given grid. We need unit margins in every direction, and the same table must give the right answer for all dilations.

There is also a direct precedent for hardness at scale one. In Marx's precoloring problem on cubic bipartite graphs~\cite[Theorem 2.3]{marx}, delete the properly precolored edges and give each remaining edge middle margin one. At each endpoint prescribe exactly the colors still missing there. The two sides miss each color equally often, and integral tables of scale one are exactly extensions to three colors. The one-length promise of Theorem~\ref{th:complexity} controls all other dilations as well.

\lab{Arithmetic predicates.}
Nguyen and Pak~\cite[Lemma 5.1]{nguyen} encode nonuniform complexity classes on integer intervals by short Presburger expressions. Our input encoding uses a single scale parameter of a network. The existential projection is the familiar one in projected model counting~\cite{aziz}. For explicitly listed integer generators, Frobenius threshold hardness was stated by Matsubara~\cite{frobenius} and proved in a later account by Rothvoss~\cite{rothvoss}. Together with the generator construction this gives another route to tail hardness. Compare Matsubara~\cite{gaps} on gap counting. Our reductions proceed directly from Boolean predicates and track distinct lengths one for one.

\section{A certificate for every interactive protocol}\label{sec:cuts}

\begin{theorem}[Three saturated cuts]\label{th:cuts}
For balanced nonnegative integer capacities and demands, length $m$ is feasible exactly when a table $X_{viw}\in\N$ satisfies
\begin{equation}\label{eq:table}
 \sum_w X_{viw}=m R_{vi},\qquad
 \sum_i X_{viw}=m M_{vw},\qquad
 \sum_v X_{viw}=m C_{wi}.
\end{equation}
In that case three rounds of bit routing suffice.
\end{theorem}

\begin{proof}
A table splits message $i$ into groups of $X_{viw}$ bits and routes each along $S_i,v,w,T_i$. Conversely, fix a successful protocol.

\lab{Saturation.}
For each layer boundary, the entire transcript crossing it from left to right determines the message tuple. Indeed the right side starts without messages. Given these symbols, simulate it in schedule order, including all internal and reverse transmissions. Its sinks recover all messages. Hence there are at least $2^{mL}$ forward transcripts. Their full alphabet product has size at most $2^{mL}$ by~\eqref{eq:balance}. Equality makes every reverse alphabet a singleton, makes every edge spend its full budget forward, and maps inputs bijectively onto the entire forward product. Apply this argument separately to each of the three cuts.

Bundle all forward symbols on each edge into one, using singletons on missing edges. Write $a_{vi},z_{vw},y_{wi}$ for the three arrays in order. Causality and singleton reverse alphabets imply that each source's outputs depend only on its own message, each $v$'s outputs only on its row of $a$, and each $w$'s outputs only on its column of $z$. Interleaving introduces no further dependencies. Each local map is bijective. Indeed the global map between consecutive products is bijective, and it factors over disjoint inputs and outputs. Also the input tuple to $T_i$ has exactly $2^{md_i}$ possibilities and decodes all $2^{md_i}$ messages of that source. Thus this tuple is determined by message $i$ alone, hence by color column $i$ of $a$.

\lab{Two descriptions of one partition.}
Fix $w$. On pairs of arrays $(a,a')$, equality of the tuple $(z_{vw})_v$ is a product of conditions, one per row $v$. By the bijection at $w$, the same relation is equality of $(y_{wi})_i$, a product of conditions, one per color $i$. Regard the pairs of letters $(a_{vi},a'_{vi})$ as entries in a matrix.

A nonempty relation of this form is the product of its cell projections. To realize any prescribed array of projected entries, take a witness matrix for each cell. For one desired row, combine the entire color columns from its respective witnesses. This is allowed by the color description. Then combine the resulting rows by the row description. Every projected condition is an equivalence relation on its alphabet, since it is equivalently the original equivalence with all other cells fixed equally on the two sides.

Let $n_{viw}$ count the classes at the cell $(v,i)$ for this $w$. Free variation of the row with other rows fixed shows that equality of $z_{vw}$ is exactly equality of all class labels along the row. The same argument with colors gives the analog for $y_{wi}$. Both symbols attain their entire alphabets. Therefore
\[
 \prod_i n_{viw}=2^{m M_{vw}},\qquad
 \prod_v n_{viw}=2^{m C_{wi}}.
\]

\lab{Recovering the first margin.}
Map a letter $a_{vi}$ to its class labels over all $w$. This map is injective. Otherwise changing only this letter could leave the whole middle transcript unchanged. It is also onto. Choose the desired label at $(v,i)$ for each $w$, complete it with arbitrary labels in the other colors of row $v$, and choose the corresponding $z_{vw}$. The whole middle transcript ranges over a full product, so these choices occur simultaneously. It follows that $\prod_w n_{viw}=2^{m R_{vi}}$. All factors are positive integers dividing powers of two. Taking binary logarithms gives~\eqref{eq:table}.
\end{proof}

The proof uses no linearity, independence hypothesis on intermediate symbols or assumption of a three-round protocol. In particular a table can serve as a short certificate even if the initially proposed local functions had enormous descriptions.

\section{Realizing equations with three pairs}\label{sec:compile}

Work with systems of equations of the form $a+b=m$ or $a+b+c=m$ on nonnegative integer variables. Names may repeat even within an equation. An \emph{occurrence} is one position, so two appearances of the same variable are always distinct. We use the letter $i$ for a commodity, also called a color, with color arithmetic modulo three.

\begin{lemma}[Three rotations]\label{lem:rot}
A nonempty system of $J$ equations with $H$ occurrences has a single network in the unit class that works at precisely its feasible lengths $m$. Its order is $21H+3J+6\le66J+6$, with $81H$ edges and common demand $9H$. It has the structural bounds of Theorem~\ref{th:window}.
\end{lemma}

\begin{proof}
Let $\sigma$ cycle all occurrences of each name, and let $\tau$ cycle positions in each equation. For $p=(h,s)$, an occurrence and a rotation, write
\[
 p^+=\begin{cases}(h,s+1)&s=0,1,\\(\sigma h,0)&s=2,\end{cases}
 \qquad \widehat p=(\tau h,s).
\]
Create rows $P_p,N_p,V_p$ in the first relay layer, each adjacent to all three sources. A \emph{link of type $s$} from row $a$ to row $b$ means a fresh second-layer column adjacent to $a,b,T_s,T_{s+1}$. Its orientation only orders the two input rows. The table amounts in colors $s,s+1$ are necessarily $(t,m-t)$ at $a$ and $(m-t,t)$ at $b$, for some $0\le t\le m$. Call $t$ its parameter.

For each $p$ use four links
\begin{equation}\label{eq:links}
 P_p\xrightarrow{s}V_p,\qquad V_p\xrightarrow{s+1}N_{\widehat p},
 \qquad P_p\xrightarrow{s+2}N_p,\qquad P_p\xrightarrow{s+1}N_{p^+}.
\end{equation}
For each equation $j$ and rotation $s$, create a further column touching the $V_{(h,s)}$ for all occurrences $h$ in $j$. Join it to $T_s,T_{s+2}$, and also $T_{s+1}$ if $j$ has three terms.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,font=\small,
 row/.style={draw,rounded corners=2pt,minimum width=1.12cm,minimum height=.6cm,fill=white},
 col/.style={draw=ink,fill=ink!9,circle,inner sep=2pt,minimum size=6mm}]
 \node[row] (p) at (0,1) {$P_p$};
 \node[row] (v) at (3.55,1) {$V_p$};
 \node[row] (n) at (7,1) {$N_{\widehat p}$};
 \node[row] (q) at (3.55,2.15) {$N_p$};
 \node[row] (e) at (3.55,-.15) {$N_{p^+}$};
 \node[col] (a) at (1.72,1) {$s$};
 \node[col] (b) at (5.27,1) {$s{+}1$};
 \node[col] (c) at (1.72,2.15) {$s{+}2$};
 \node[col] (d) at (1.72,-.15) {$s{+}1$};
 \draw (p)--(a)--(v)--(b)--(n);
 \draw (p)--(c)--(q) (p)--(d)--(e);
 \draw[ink,dashed] (v.south east) -- (5.27,-.15)
 node[right,font=\small] {equation column};
\end{tikzpicture}

\small The four private columns in~\eqref{eq:links} are labeled by type. Terminal edges are omitted.
\end{center}

Every $P$ has one outgoing link of each type. Every $N$ has one incoming link of each type, using the inverse permutations for the second and fourth families. Every $V$ has two links and an equation column. Each column has equally many rows and sink neighbors. The four link families supply $8H$ edges per sink by rotation, and the equation columns supply another $H$. There are $9H$ rows and $12H+3J$ columns. All three layer cuts have $27H$ edges. This verifies balance and the counts. The graph is simple and bipartite with nonterminal degrees four or six. Every vertex lies within three hops of $S_0$.

At a $P$ row, writing $t_s$ for the outgoing parameter of type $s$, the color-$s$ total is $t_s+m-t_{s-1}=m$. Thus all three parameters coincide. At an $N$ row the same calculation with complementary amounts equates all incoming parameters. The last two links in~\eqref{eq:links} propagate equality around the full $p^+$ cycle. Denote the common value by $x_h$. It is independent of rotation and obeys $x_{\sigma h}=x_h$.

The first two links at $V_{(h,s)}$ have parameters $x_h$ and $x_{\tau h}$. Subtracting their amounts leaves, in color order $s,s+1,s+2$,
\[
                     x_h,\quad m-x_h-x_{\tau h},\quad x_{\tau h}.
\]
Summing the first entry at the equation column gives the required equation. Conversely these residuals are nonnegative on any solution since $h,\tau h$ are distinct positions in that equation. The third entries sum to $m$ by permutation. The middle entries sum to zero for a two-term row and to $m$ for a three-term row. This constructs the entire table. Theorem~\ref{th:cuts} gives the required equivalence.
\end{proof}

\lab{A small example.}
The single equation $x+x=m$ gives $18$ rows and $27$ columns, hence $51$ vertices with the terminals and $162$ edges. The common demand is $18$. Length two admits the table with parameter one on every link. At length one the required parameter is $1/2$, excluding every protocol.

\begin{lemma}[Ordering]\label{lem:path}
Suppose the equations can be ordered so that at each boundary at most $k$ names occur on both sides. Then the graph of Lemma~\ref{lem:rot} can be chosen of pathwidth at most $71+4k$.
\end{lemma}

\begin{proof}
A path decomposition is a sequence of bags covering the vertices and edges, with each vertex in a consecutive interval of bags. Its width is the maximum bag size minus one. Cycle occurrences of each name in equation order, breaking ties by position. Assign one bag per equation with all terminals, its own rows, its equation columns and the four private columns for each of its rotated occurrences. This uses at most $6+66$ vertices.

Only the fourth link with rotation two can cross a boundary. For each live name at a boundary put in both adjacent bags the row $N_{(h,0)}$ of its first occurrence and the row $N_{(h',0)}$ of its next occurrence to the right. This covers both the return link and the forward jump from each occurrence to the next. Each added next row stays present up to its own bag and the first row stays through the last bag of the name. All intervals are connected. At most $4k$ vertices were added per bag.
\end{proof}

\section{Programming an interval}\label{sec:windows}

\lab{Row costs.}
At scale $m$ every integer variable in an equation lies in $[0,m]$. Use a fresh complement for each test. The following identities give exact implementations, where each row on the right sums to $m$.
\[
\begin{array}{c@{\qquad}l}
 a+b=c & a+b+u=m,\quad c+u=m\\
 a=b & a+u=m,\quad b+u=m\\
 a=m & a+u+u=m,\quad a+u=m
\end{array}
\]
For $a=0$ use $a+a=a$. For $a\le b$ use $a+v=b$ with fresh nonnegative slack $v$. An equation with three summands and a variable right side uses two additions. To form $q a$ with $q\ge1$, copy $a$ at the leading bit and then double, adding $a$ on a one. This costs at most
\[
              \kappa(q)=4\lfloor\log q\rfloor+2
\]
rows. Partial results do not exceed the final product. These implementations impose the bound $m$ on every output. We check this bound on the intended lifts below.

\begin{proposition}[Shift and tail]\label{prop:shift}
For integers $B,R>0$ with $R\le2B$, a formula as in Theorem~\ref{th:window} gives the spectrum
\begin{equation}\label{eq:shift}
 \{0\}\ \cup\ \{B+i:0\le i<2^r,\ \exists y\ f(i,y)\}\ \cup\ [R,\infty)
\end{equation}
on at most $66(28c+6r+\kappa(B)+\kappa(R)+17)+6$ vertices, with the same graph and demand restrictions.
\end{proposition}

\begin{proof}
Use a variable $z$ as a common scale for truth values. For each clause let $u_j$ be the variable of its $j$th literal, $1\le j\le3$. Give the clause three private nonnegative selectors with $a_1+a_2+a_3=z$. At a positive literal impose $a_j\le u_j\le z$. At a negative literal impose $a_j+u_j\le z$. At $z=1$ one selector is one and its literal is true. Conversely any satisfying assignment admits selectors by choosing a true position in each clause. At $z=0$ use all zeros.

At scale $z$ each literal test uses two rows. For a positive literal use $a_j+v+u'=z$ and $u_j+u'=z$. For a negative one use $a_j+u_j+v=z$ and $u+v=z$ with fresh $u$. With the selector sum this is seven rows per clause. Convert each to a test at scale $m$ by requiring its sum equal to the variable $z$ using at most four rows. This accounts for $28c$ rows even with repeated literals. Reserve two more for $z=z$, ensuring $z\le m$.

Write $x_0,\ldots,x_{r-1}$ for the designated truth values. Require $x_i\le z$ even when the variable never occurs. Form the integer $b=\sum_{i<r}2^i x_i$ by starting at zero and reading the bits from high to low, doubling and adding one variable per step. The comparisons and arithmetic take at most $6r+4$ rows, including an initial zero and room for a bound on $z$.

Finally require
\begin{equation}\label{eq:arith}
             m=Bz+b+w,\qquad u=Rt,\qquad w=u+s,\quad 0\le s\le u.
\end{equation}
The two multiplications cost at most $\kappa(B)+\kappa(R)$ rows. The comparison and addition for $w$ take four rows. Two additions and the final full-value test take six more. This gives $28c+6r+\kappa(B)+\kappa(R)+16$ rows, with one optional fresh two-term equation to guarantee a nonempty system.

A possible $w$ is either zero or at least $R$. Conversely, for any $w\ge R$ take $t=\lfloor w/R\rfloor$ and $s=w\bmod R$, so $s<R\le Rt$. For $0<m<R$, we must have $w=0$ and $z<2$ since $R\le 2B$. If $z=0$ then $b=0$, which is impossible. Thus $z=1$, exactly the satisfying-assignment branch. Conversely such an assignment realizes $m=B+b$ with $w=0$. At zero and on the tail set $z=b=0$ and $w=m$. All intermediate sums in these choices are bounded by $m$, since the arithmetic has nonnegative terms and the scaled clause tests have total at most $z$. This proves~\eqref{eq:shift} by Lemma~\ref{lem:rot}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:window}]
Take $B=2^r$ and $R=2^{r+1}$, so $\kappa(B)+\kappa(R)=8r+8$. The positive tail witnesses attainment of the cut bound. Given indexed occurrences, form one list per name, closing each cyclically. The number of operations per row and per occurrence is constant. The multipliers require reading their bits only. In the word model identifiers need $O(\log(c+r+2))$ bits after discarding unused existential names. Neither $2^r$ nor the message tuple has to fit in a machine word. Output adjacency lists and the common demand, which have a polynomial bit encoding.
\end{proof}

\lab{Five and six, but no seven.}
Use input bits $x_0,x_1$ and one existential bit $y$, with formula
\[
 (x_0\vee x_1\vee y)\wedge (x_0\vee x_1\vee\neg y)
 \wedge(\neg x_0\vee\neg x_1\vee\neg x_1).
\]
The first two clauses exclude $00$ and the third excludes $11$. Each of the remaining two inputs has two witnesses. With $B=4$ and $R=8$ the four satisfying assignments give just two successful lengths below eight, in addition to zero.
\begin{center}
\begin{tikzpicture}[x=.85cm,y=.7cm]
 \draw[gray] (-.23,0)--(11.75,0);
 \draw[ink,line width=1.7pt,->] (8,0)--(11.9,0);
 \foreach \m in {0,...,11} {
   \draw[fill=white] (\m,0) circle (2.6pt);
   \node[below] at (\m,-.1) {\small$\m$};
 }
 \foreach \m in {0,5,6,8,9,10,11} {\fill[ink] (\m,0) circle (3pt);}
 \draw[ink] (3.6,.32)--(3.6,.54)--(7.4,.54)--(7.4,.32);
 \node[above] at (5.5,.54) {\small four inputs};
 \node[above] at (9.85,.32) {\small full tail};
\end{tikzpicture}
\end{center}
Here filled points are feasible. The construction also permits $r=0$. Taking $R=B+1$ then leaves just the single question of satisfiability at $m=B$.

\section{How far must one look?}\label{sec:bounds}

For any graph in our model, zero works and feasible lengths add by concatenating protocols, splitting each message accordingly. Thus every spectrum is an additive submonoid of $\N$. A nonzero such monoid is finitely generated. Take its least positive member $a$ and the least member of each occupied residue class modulo $a$. Every member is a representative plus a nonnegative multiple of $a$. In particular each fixed spectrum is eventually periodic.

\lab{A small representation from a list.}
Given positive generators $g_j$, impose $m=\sum_j g_j x_j$ on nonnegative integers. Compute products by binary expansion and add them successively from zero. All partial sums and counts are at most $m$ on any solution. Including zero, the final full-value test and one optional padding row, at most $5+\sum_j(\kappa(g_j)+2)$ equations suffice. This applies also to the empty list where the sum is zero. Process one term at a time. Only its input, current product, running total and constantly many local intermediates need remain live. Lemmas~\ref{lem:rot} and~\ref{lem:path} prove the list bound in Theorem~\ref{th:size}, including the stated constant for $g_1=q$. Taking $q=2^k$ already gives a least positive length exponential in the order bound.

\lab{An upper bound in the opposite direction.}
Call a positive member an \emph{atom} if it is not the sum of two positive members. The atoms generate by induction on length. For a unit-class graph put $v=|V|$ and define
\[
              H_v=4^{9v+1},\qquad A_v=(9v+1)H_v.
\]

\begin{proposition}\label{prop:atoms}
A nonzero spectrum in the unit class has a positive member at most $H_v$. Every atom is at most $A_v$. Some period $a\le H_v$ works for all lengths from $H_v A_v$ on. To decide containment in any other spectrum it suffices to test inclusion through $A_v$.
\end{proposition}

\begin{proof}
Omit cells with any zero margin and write~\eqref{eq:table} as $D x=m b$ with $x\ge0$. If all demands vanish the full spectrum works. Otherwise there are at most $3v$ middle edges by balance and at most $p\le9v$ eligible cells. A column of $D$ has precisely three ones. We prove the stronger bounds $U=3^{p/2}$ for a positive member when one exists and $\max(1,pU)$ for atoms.

Given any real solution at a positive scale, normalize to scale one. Among solutions supported inside its support choose one with the fewest positive coordinates. The corresponding columns are linearly independent. Otherwise subtract a suitable multiple of a dependence with at least one positive entry until the first coordinate vanishes. Choose an invertible square row restriction on these columns. By Cramer's rule, multiplication by the absolute determinant gives a nonnegative integer table on this support at a positive integer scale at most $U$, by Hadamard's inequality. This proves the first bound.

Start now with an integer solution at scale $m>pU$. Subtract a real multiple of the short integer table just found, as large as possible subject to nonnegativity. The residual scale is nonnegative by any positive margin. If its scale is zero then all entries vanish, since every cell contributes to a margin. Otherwise repeat on the strictly smaller support. There are at most $p$ steps, so
\[
             x=\sum_{\ell}\lambda_\ell x^\ell,\qquad
             m=\sum_\ell\lambda_\ell m_\ell,\qquad
             1\le m_\ell\le U,\quad\lambda_\ell\ge0.
\]
Some $\lambda_\ell>1$. Subtracting $x^\ell$ \emph{once} from the original integer table leaves a nonnegative integer table at a strictly positive smaller scale. This proves the atom bound. The displayed $H_v,A_v$ dominate these estimates. Containment follows by testing the atoms and using addition on the other side.

Choose any feasible $0<a\le H_v$. Express each least residue representative as a sum of atoms. Its partial sums, starting with zero, cannot repeat a residue, since one could then delete the positive intervening sum. Thus every occupied residue has a representative at most $a A_v$. Above this threshold the occupied residues are filled by adding $a$, proving periodicity.
\end{proof}

In particular the upper and lower exponential orders for the least positive length agree within the unit class. The bound on atom size is also a bit bound. Although enumerating every length through $A_v$ can be costly, specifying one of them needs only $O(v+1)$ bits.

\section{Decision, nonuniform families and counting}\label{sec:complexity}

The input lists the layers and edges explicitly with their terminals and demands. Balance and the binary margins can be checked in polynomial time. Numerical query parameters use binary unless fixed in advance. Decision reductions are polynomial-time many-one reductions. Hardness under additional promises means that all outputs of the reduction satisfy the promises. Membership in the stated classes holds already on the full unit class, without a promise-recognition test.

\begin{proof}[Proof of Theorem~\ref{th:complexity}]
\lab{One length.}
A table has at most $3|V||W|$ entries, each at most $m$. Thus a polynomial-size witness suffices even when $m$ is supplied in binary. For hardness reduce three-CNF satisfiability by taking no input bits, $B$ as prescribed, and $R=B+1$ in Proposition~\ref{prop:shift}. Since $B\ge1$, this choice satisfies $R\le2B$. For variable $B$ the construction cost grows with its bit length. In particular the two possible spectra differ at just one length. The witness here is a routing table, so no polynomial upper bound on general protocol descriptions is needed.

\lab{A whole tail.}
For any positive $B$, the tail is included exactly when every length in $[B,2B)$ works. Indeed a length at least $2B$ reduces by subtracting $B$, and one can add $B$ back. Universally quantify a candidate length in this range and existentially supply a verified table. This puts the problem in $\PP$.

For hardness take any predicate with a universal string $x$ followed by an existential string $y$ and a polynomial-time test, with both lengths polynomial in the original instance size. Fix the instance and build a polynomial-size Boolean circuit for the test. One explicit construction unrolls the computation for its polynomial time bound, recording the machine state and head markers at tape cells, with each successive configuration computed by local gates. Halting states persist. For each fan-in-two gate introduce an existential output bit. Forbid each incorrect truth-table row by a clause on its inputs and output, and require the final output true. Copy literals to fill short clauses. The resulting formula has a satisfying extension at $x$ exactly when the original existential test succeeds. With $r=|x|$, Theorem~\ref{th:window} gives tail inclusion from $2^r$ exactly for a yes instance. This argument also works with no universal bits.

\lab{Containment and equality.}
Compare the constructed graph $G$ with a graph $U$ accepting zero and all lengths from $2^r$ on, obtained with the same inputs and no clauses. Always $\Spec(G)\subseteq\Spec(U)$. Both the reverse inclusion and equality express totality. Conversely, by Proposition~\ref{prop:atoms} a failure of containment has a counterexample of polynomial bit length. Universally quantify a length through the bound and a proposed table on the left. For a valid table require an existential table on the right. Malformed or out-of-range universal proposals impose no condition. Equality uses one additional universal bit selecting the direction, with the corresponding left bound.

\lab{Families.}
For each $r$ take a graph $G_r$ of polynomial order and interpret $x\in\{0,1\}^r$ by asking whether $2^r+\sum_{i<r}2^ix_i$ is feasible. The graph description is polynomial advice, since the margins are binary and degrees bound the demands. The preceding certificate works in nondeterministic polynomial time. In reverse, hardwire the polynomial advice of an $\NP/\mathrm{poly}$ verifier in its circuit, then convert the circuit to the projected formula and apply Theorem~\ref{th:window}. With no advice the construction is polynomial time from $1^r$. Conversely such a uniform family can be generated before guessing a table, giving the claimed $\NP$ equivalence.

\lab{Counting.}
For $\mathcal C=\NP$ or $\mathrm{coNP}$ let $\#\!\cdot\mathcal C$ count strings of a specified polynomial length in a predicate from $\mathcal C$, once per string. In a query interval $[a,b]$ with $0\le a\le b$, use fixed-width unsigned encodings of length sufficient for $b$, including leading zeros. One may pad the width to the full input length. Require interval membership in \emph{both} predicates, so an out-of-range encoding is never counted. Feasibility has an $\NP$ predicate and infeasibility a $\mathrm{coNP}$ predicate. For hardness use the circuit conversion for the $\NP$ predicate, or for the complement of the $\mathrm{coNP}$ predicate, with the counted bits as input. The interval $[2^r,2^{r+1}-1]$ places exactly one length at each input. Count successes in the first case and failures in the second.

\lab{Bounded pathwidth.}
Let $h\ge r$ count all relevant variables including the designated ones, ordered with inputs first. Use
\[
                   B=2^h,\qquad R=B+2^r.
\]
The shift preserves the number of lengths in the queried interval and $R\le2B$. To avoid keeping all the truth variables live, use a single integer $W_*$ for the assignment. Independently for each clause, read it again with fresh local variables satisfying
\[
    u_0=W_*,\qquad u_j=2u_{j+1}+v_j,\quad v_j\le z\quad(0\le j<h),
    \qquad u_h=0 .
\]
Retain only the at most three digits needed until the clause is checked. Use a further read for the input sum even when there are no clauses. In that read, generating digits from high to low allows the input accumulator to follow the same order. At $z=1$ uniqueness of binary expansion enforces consistency. Every desired word satisfies $W_*<2^h\le m$ in this branch. At $z=0$ take the word and digits zero. The argument of Proposition~\ref{prop:shift} still excludes other cases below $R$.

These operations take $O((c+1)(h+1))$ equations, including the multipliers. Between reads only $W_*$ and $z$ need survive until the final arithmetic. Within a read the previous partial expansion, selected digits, input accumulator and local gate variables use constantly many names at once. Take fresh complements at each operation. The ordering lemma gives bounded pathwidth. Use the shifted interval $[B,R)$ for counting, the tail from $B$ for totality, and $\{0\}\cup[B,\infty)$ as comparison spectrum, available at bounded width by the empty-formula case with no inputs and tail threshold $B$. For membership take $r=0$ and ask about the binary length $2^h$. This last length depends on the formula.
\end{proof}

\lab{Why binary length matters.}
Given a path decomposition of width $w$, membership in the unit class has a direct algorithm polynomial in the input size for fixed $w$ and fixed $m$. Delete the terminals from the bags. For each middle edge choose a triple of nonnegative amounts totaling $m$ when its endpoints are together, processing it exactly once. Store for each active vertex the three accumulated color totals, rejecting overflow beyond the prescribed incident margins. At its last bag require equality and forget the vertex. Histories with the same active totals have the same possible continuations, since every edge touching a forgotten vertex has already been processed. Thus at most $(m+1)^{3(w+1)}$ states per step suffice. This dependence on $m$ does not give polynomial time in its binary length.

\section{Worst-case graph order}\label{sec:order}

We finish Theorem~\ref{th:size}. Two constraints on succinctness work in opposite directions. A bounded-degree graph at low pathwidth has a short description. In a construction from a dense generator set, many different blocks of consecutive integers can share the same list of allowed residues.

\subsection{Counting possible descriptions}

Put $b_0=\lfloor M/4\rfloor$. For each subset of $[b_0,2b_0)$ include exactly that subset together with zero and every integer at least $2b_0$. These $2^{b_0}$ spectra are additive and cofinite. The interval $[2b_0,4b_0)$ generates the full tail by repeated subtraction of $2b_0$. Thus these examples satisfy both the generator and conductor bounds.

Consider all simple unit graphs of order at most $n$ allowed in the minimization, even outside the layered class. The number of descriptions needed up to isomorphism is at most
\begin{equation}\label{eq:count}
                 2^{O(n\log(2+\min\{w,n\}))}.
\end{equation}
To see this, keep the six labeled terminals throughout a path decomposition. Between consecutive bags forget vertices leaving the bag, then introduce arrivals one by one. Include empty nonterminal bags at the ends. Each nonterminal is introduced and forgotten once. Assign it the least free slot at introduction, and list its at most six already present neighbors by slot or terminal. Every edge appears at the later introduction of its endpoints, since adjacent intervals overlap. Record edges between terminals separately. Each forget operation names a slot. There are at most $\min\{w+1,n\}$ active nonterminals, so each instruction uses $O(\log(2+\min\{w,n\}))$ bits.

For spectra with a positive member, the common integer demand is bounded by a source degree. Holding other messages fixed, all symbols sent across the source cut must distinguish its messages by simulation of the complement. Thus $O(\log(2+n))$ additional bits suffice for this parameter. No schedule is part of a graph description, since feasibility quantifies over all protocols. This proves~\eqref{eq:count} for the required family. Comparing exponents gives the lower bound when $n<M$, while $n\ge M$ already suffices. Unrestricted graphs admit a single bag of order $n$.

\subsection{Sharing equal residue sets}

First observe that $\sum_{i=0}^{K-1} i u_i$ for nonnegative integer counts can be formed in $O(K)$ additions. In descending order from $K-1$ to $1$, add $u_i$ to a running sum, then add the running sum to an accumulator. Each $u_i$ contributes exactly $i$ times. Index zero is omitted. Both registers stay within the final weighted sum.

Let $G\subseteq[1,M]$ be the allowed generators. Divide into blocks of length $b$, giving block $i$ pattern
\[
               P_i=\{r:0\le r<b,\ bi+r\in G\}.
\]
Use a block count $a_i$ and, for each distinct pattern $P$, a count $c_{P,r}$ for each $r\in P$. We impose the equations
\begin{align}
  \sum_{i:P_i=P} a_i &= \sum_{r\in P} c_{P,r}\qquad\text{for every }P,
                    \label{eq:patterns}\\
             b\sum_i i a_i + \sum_P\sum_{r\in P} r c_{P,r} &= m. \label{eq:mass}
\end{align}
They are equivalent to writing $m$ as a sum of generators, allowing repetitions. In one direction count the terms. In the other, separately for each pattern, pair the multiset of block indices and the multiset of residues in any order. All pairs are allowed because the permitted residues are identical within that pattern. Empty patterns force zero counts. In block zero, residue zero is excluded. Thus every formed generator is positive. The total number of terms is at most $m$, controlling even counts with weight zero.

For example, let $b=4$ and take two blocks $i=1,3$ with pattern $\{0,2\}$. One copy of each block and one copy of each residue may produce $4+14$ or $6+12$. The loss of the pairing data preserves the total $18$. Sharing counts across different patterns could introduce forbidden generators.

Equality~\eqref{eq:patterns} costs a linear number of additions in the lists of counts. Use the descending sums for the block and residue terms of~\eqref{eq:mass}, filling missing entries with zero. All partial sums stay bounded by $m$ on a representation. There are at most $2^b$ patterns, so the cost in equations is
\[
                    O(1+M/b+b2^b).
\]
This includes multiplication by $b$ and the full-value test. With $b=\max(1,\lfloor(\log M)/2\rfloor)$ it proves the unrestricted upper bound.

\subsection{Controlling the width}

Choose $2\le K\le M$, let $b=\max(1,\lfloor(\log K)/2\rfloor)$, and set $D=Kb$. Write each generator uniquely as
\[
                 Dj+bi+r,\qquad 0\le i<K,\quad 0\le r<b.
\]
Within each chunk $j$ of $K$ blocks apply the pattern equations with residues allowed exactly when $Dj+bi+r\in G$. Pair only within a chunk and pattern. Compute its total count $A_j$ and local offset sum $s_j$ from the left side of~\eqref{eq:mass}. Require
\[
                     D\sum_j j A_j+\sum_j s_j=m.
\]
Here a zero offset is allowed in a positive chunk. Its multiplicity is included in $A_j$. The same pairing argument shows equivalence at every $m$. On a genuine sum of generators the total count is at most $m$, the offset subtotal is at most $m$, and multiplying the final chunk-index sum by $D$ stays within $m$.

Process chunks in descending order, retaining the running sums for $\sum j A_j$ and the offset accumulator. The calculation of each chunk uses $O(K+b2^b)=O(K)$ equations and at most $O(K)$ names live together. Zero and complement variables can be local. Multiplying by $D$ takes $O(\log(2+D))$ further operations with a bounded number of live names. There are $O(1+M/(Kb))$ chunks. Lemmas~\ref{lem:rot} and~\ref{lem:path} therefore give
\[
       \text{order } O\!\left(K+\frac{M}{\log(2+K)}\right),
       \qquad \text{pathwidth at most } CK+C
\]
with an absolute $C\ge1$. For $w\ge4C$ and large $M$, take
\[
               K=\min\big\{\lfloor w/(2C)\rfloor,\lfloor\sqrt M\rfloor\big\}.
\]
The width is at most $w$, $\log(2+K)$ is within absolute factors of $\log(2+\min\{w,M\})$, and $K\le\sqrt M$ is absorbed by the second term. For the conductor version, $M$ is feasible and subtracting it from any length at least $2M$ keeps us in the monoid. Its positive members below $2M$ therefore generate. Replacing $M$ by $2M$ changes the bounds only by an absolute factor. This proves Theorem~\ref{th:size}.

\section{Scope and verification}\label{sec:scope}

The decision upper bounds use the prescribed layers and exact balance. The counting lower bound on graph order needs neither. It remains open here how succinct the worst spectra can be without a nonterminal degree restriction, and how to approximate the smallest representation of a specified monoid. The finite result also leaves open how much a protocol could gain at a missing length if some loss of rate or probability of error were permitted.

\lab{Provenance.}
OpenAI Codex, working under Joshua Nunley's direction, developed the mathematical arguments, prepared the formalization and checks, and drafted the text. The arguments for the undirected model are given here in full. They do not invoke a reduction from index coding.

\lab{Formal results.}
The accompanying \href{https://github.com/joshnunley/length-windows/tree/v1.0.0}{Lean 4 development} uses \texttt{FullCuts.Achieves} for the existence of a finite causal schedule and \texttt{Grid} for the integer certificate. Theorem~\ref{th:cuts} is \texttt{exact\_protocol\_iff}. The results \texttt{compile}, \texttt{sat\_window} and \texttt{network\_threshold} give the equation construction, the shifted spectrum and the network with its explicit order bound and universal input equivalence. The result \texttt{single\_exception} gives the two-spectrum promise. The files also prove the generator representation, the explicit divisibility example, the bounds $H_v,A_v$ with the corresponding comparison and periodicity tests, and the integer pairing identity \texttt{compress\_patterns}.

\lab{Written arguments and diagnostics.}
The graph terminology, diameter, path decompositions, maximality by the cut bound, sharper determinant estimate, complexity classifications and asymptotic size law rely on the written proofs. The pairing identity treats the two marginals within each class. The choice and cost of the classes remain part of Section~\ref{sec:order}. The companion's exact rational elimination checks six small networks independently of the link formulas, including the 51-vertex example. Further tests check all three margins of selected window witnesses and compare compressed and direct sums on small generator sets. No finite search is needed as a premise for any theorem.

\end{document}